\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.04in,top=1.02in,bottom=1.02in,headheight=23pt,headsep=15pt,footskip=25pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.93]{helvet}
\usepackage{microtype,graphicx,booktabs,enumitem,xcolor,titlesec,fancyhdr,caption}
\definecolor{ink}{HTML}{143A4C}
\definecolor{wave}{HTML}{066662}
\definecolor{rust}{HTML}{A34128}
\definecolor{dim}{HTML}{4D616B}
\usepackage[colorlinks=true,linkcolor=wave,citecolor=wave,urlcolor=wave,bookmarksnumbered=true]{hyperref}
\setlist{itemsep=2pt,topsep=3pt,leftmargin=2.2em}
\setlist[enumerate]{label=\textup{(\roman*)}}
\titleformat{\section}{\Large\bfseries\color{ink}}{\textcolor{rust}{\thesection}}{.65em}{}
\titlespacing*{\section}{0pt}{12pt plus 2pt}{5pt}
\newtheoremstyle{tidy}{7pt}{7pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{tidy}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\alt}{\operatorname{alt}}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathsf T}
\newcommand{\Mf}{\mathcal M^{\mathrm{flip}}_{k,n}}
\newcommand{\Af}{\mathcal A^{\mathrm{flip}}_{k-2,n}}
\newcommand{\Lt}{\tilde\Lambda}
\newcommand{\lt}{\tilde\lambda}
\newcommand{\Cd}{\ddot C}
\newcommand{\xo}{\hat x}
\newcommand{\xf}{\check x}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\lead}[1]{\par\noindent{\bfseries\color{ink}#1.}\enspace}
\DeclareCaptionLabelSeparator{gap}{.\enspace}
\renewcommand{\headrulewidth}{.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{wave}\leaders\hrule height \headrulewidth\hfill}}
\fancypagestyle{first}{\fancyhf{}\renewcommand{\headrulewidth}{0pt}\fancyfoot[R]{\small\color{dim}\thepage}}
\newcommand{\front}[2]{%
\thispagestyle{first}
\noindent{\sffamily\footnotesize\bfseries\color{wave}LEARNED RESPONSE LABS}\par
\vspace{6pt}\noindent{\color{ink}\fontsize{23.2}{28}\selectfont\bfseries #1\par}
\vspace{3pt}\noindent{\color{ink}\large #2\par}
\vspace{6pt}\noindent{\large Adam Guetz}\footnote{ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}; \href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}. See ``A note on process'' for authorship and review status.}\hfill{\small\sffamily\color{dim}December 26, 2026}\par
\vspace{3pt}\noindent{\color{wave}\rule{\linewidth}{.65pt}}\par\vspace{4pt}}
\newcommand{\shorttitle}{What surrounds a folded ring?}
\hypersetup{pdftitle={What surrounds a folded ring?},pdfauthor={Adam Guetz}}

\pdftrailerid{}
\begin{document}
\front{What surrounds a folded ring?}{Every point of the ambient $m=4$ amplituhedron lies in an amplituhedron}

\noindent An amplituhedron is made from external data: a positive matrix $Z$, or a pair of positive spaces $(\Lambda,\Lt)$. Galashin's \emph{ambient}
amplituhedra need no such data. Sign conditions alone describe their points, and he asks whether each of these points still comes from external data
\cite[Question~8.25]{Gal}. \textbf{For $m=4$ the answer is yes}, for both kinds of amplituhedra. The points of one kind are closed chains of rigid bars that lie
flat in the plane in two ways, open and folded. We put the open ring on a square of paper and fold the square flat such that the ring gets folded as well. Then the
paper inside the ring is a point of the positive Grassmannian, and the paper outside is the external data. It follows that a collection of cells tiles the ambient
amplituhedron if and only if it tiles the amplituhedra of all external data.

\begin{figure}[ht]
\centering
\includegraphics[width=.9\linewidth]{square.pdf}
\caption{A square of paper with a ring of six bars ($n=6$, $k=3$), and the same square folded flat. Dark paper has been turned over. The red line is the ring, open on
the left and folded on the right. The corners $q_1,q_2,q_3,q_4$ of the square go to $A_1,A_2,A_3,A_2$.}\label{fig:square}
\end{figure}

\section{The question}\label{sec:question}

\lead{Spaces}
Let $2\le k\le n-2$. A $d$-dimensional subspace of $\R^n$ is in $\Gr_{>0}(d,n)$, or in $\Gr_{\ge0}(d,n)$, if the maximal minors of a matrix with this row space are all
positive, or all nonnegative, up to one common factor. For a space $V$ let $\alt(V)$ be the space that we get by changing the sign of every second coordinate. The map
$V\mapsto\alt(V^\perp)$ takes $\Gr_{>0}(d,n)$ to $\Gr_{>0}(n-d,n)$, and $\Gr_{\ge0}(d,n)$ to $\Gr_{\ge0}(n-d,n)$.

\lead{Amplituhedra}
For $Z\in\Gr_{>0}(k+2,n)$ the \emph{amplituhedron} $\mathcal A(Z)$ consists of all spaces $\Cd^\perp\cap Z$ with $\Cd\in\Gr_{\ge0}(k-2,n)$ \cite{AT,AHTT}. They have
dimension $4$. For a $4\times n$ matrix $V$ with columns $V_i$ put $V_{i+n}=(-1)^{k-1}V_i$ and $[a\,b\,c\,d]=\det(V_a,V_b,V_c,V_d)$. The \emph{ambient amplituhedron} $\Af$ is the set
of all $V\in\Gr(4,n)$ such that
\begin{equation}\label{eq:flip}
\begin{gathered}
 [i\;i{+}1\;j\;j{+}1]>0\quad\text{for } i+2\le j\le i+n-2,\\
 [1\,2\,3\,4],\,[1\,2\,3\,5],\,\ldots,\,[1\,2\,3\,n]\quad\text{changes its sign $k-2$ times.}
\end{gathered}
\end{equation}

\lead{Rings}
Let $\lambda$ and $\lt$ be orthogonal planes in $\R^n$, each given by a $2\times n$ matrix. We read the columns $\lambda_i$ and $\lt_i$ as complex numbers and put
$\lambda_{i+n}=(-1)^{k-1}\lambda_i$ and $\lt_{i+n}=(-1)^{k-1}\lt_i$. The pair $(\lambda,\lt)$ is a \emph{positive ring} if
\begin{enumerate}
\item the vectors $\lambda_1,\ldots,\lambda_{n+1}$ turn to the left by less than $\pi$ at each step and by $(k-1)\pi$ in total, and $\lt_1,\ldots,\lt_{n+1}$ turn to the left by less
than $\pi$ at each step and by $(k+1)\pi$ in total,
\item $S_{ij}=\sum_{i<a<b\le j}\det(\lambda_a,\lambda_b)\det(\lt_a,\lt_b)>0$ for $i+2\le j\le i+n-2$.
\end{enumerate}
The set $\Mf$ of all positive rings is the ambient momentum amplituhedron \cite[eq.~(1.19)]{Gal}. Here is the picture behind the name. Since $\lambda\perp\lt$, the sums of the
$\lambda_i\overline{\lt_i}$ and of the $\lambda_i\lt_i$ are zero. So there are two closed polygons with the corners $\xo_i$ and $\xf_i$, where
\begin{equation}\label{eq:outline}
 \xo_i-\xo_{i-1}=\lambda_i\overline{\lt_i},\qquad \xf_i-\xf_{i-1}=\overline{\lambda_i\lt_i},\qquad \abs{\xo_i-\xo_j}^2-\abs{\xf_i-\xf_j}^2=4S_{ij}.
\end{equation}
They are the \emph{open} and the \emph{folded outline} of a chain of $n$ rigid bars. Two joints of the chain that are not neighbors are closer to each other in the folded
position. The outlines depend on the matrices that we choose for $\lambda$ and $\lt$. We fix one choice.

\lead{Pairs}
Let $\Lambda^\perp\in\Gr_{>0}(k-2,n)$ and $\Lt\in\Gr_{>0}(k+2,n)$. The \emph{momentum amplituhedron} $\mathcal M(\Lambda,\Lt)$ consists of all $(C\cap\Lambda,\,C^\perp\cap\Lt)$ with
$C\in\Gr_{\ge0}(k,n)$ \cite{DFLP}. Both spaces have dimension $2$. The numbers $S_{ij}$ of such a point are sums of products. One factor is a nonnegative function of $C$, the other
one a quadratic polynomial in the minors of $\Lambda^\perp$ and $\Lt$. If all these polynomials have nonnegative values, the pair is \emph{immanant-nonnegative}
\cite[Definition~6.6]{Gal}. Galashin shows this for all pairs that come \emph{from an annulus} \cite[Definition~4.17, Proposition~6.13]{Gal}. For them one planar graph in an annulus, with
$n$ ends on the inner circle and four on the outer one, represents both spaces: its matchings that use no outer end give the minors of $\alt(\Lambda)$, and those that use all
four outer ends give the minors of $\alt(\Lt^\perp)$. For such a pair $\Lambda^\perp\subset\Lt$.

\medskip\noindent\textbf{Question} (Galashin \cite[Question~8.25]{Gal}). \emph{Let $(\lambda,\lt)\in\Mf$. Is there always an immanant-nonnegative pair with $\lambda\subset\Lambda$ and
$\lt\subset\Lt$? Let $V\in\Af$. Is there always a $Z\in\Gr_{>0}(k+2,n)$ with $V\subset Z$?}

\begin{theorem}\label{thm:main}
\begin{enumerate}
\item For every positive ring $(\lambda,\lt)$ there is a pair $(\Lambda,\Lt)$ from an annulus with $\lambda\subset\Lambda$ and $\lt\subset\Lt$.
\item For every $V\in\Af$ there is a $Z\in\Gr_{>0}(k+2,n)$ with $V\subset Z$.
\end{enumerate}
\end{theorem}

So the answer is yes in both cases. Part (ii) follows from results of Galashin in half a page (Section~\ref{sec:Z}). For part (i) we fold paper. Galashin glues a graph for $(\Lambda,\Lt)$ around a graph
for $C$ and gets a graph for a ring of four bars \cite[Section~4.4]{Gal}. We go in the other direction. The square of paper is a ring of four bars, and we cut it along the given ring. Its creases form a planar graph. The angles
between them tell us how many facets there are around any given set of facets (Section~\ref{sec:count}). This gives the matchings that a nonnegative space needs (Section~\ref{sec:cut}), and the directions of the creases give the right signs
(Section~\ref{sec:numbers}).

\begin{corollary}\label{cor:union}
The ambient amplituhedra are the unions
\[
 \Af=\bigcup_{Z}\bigl\{\Cd^\perp\cap Z:\Cd\in\Gr_{>0}(k-2,n)\bigr\},\qquad
 \Mf=\bigcup_{(\Lambda,\Lt)}\bigl\{(C\cap\Lambda,\,C^\perp\cap\Lt):C\in\Gr_{>0}(k,n)\bigr\}
\]
over all $Z\in\Gr_{>0}(k+2,n)$ and over all immanant-nonnegative pairs, or only over those from an annulus.
\end{corollary}

\begin{corollary}\label{cor:tilings}
Let $\mathbf f$ be a set of fully $2$-separated cells of $\Gr_{\ge0}(k,n)$ of dimension $2n-4$, and let $\ddot{\mathbf f}$ be the set of the T-dual cells of
$\Gr_{\ge0}(k-2,n)$. The following are equivalent.
\begin{enumerate}
\item $\mathbf f$ tiles $\Mf$.
\item $\ddot{\mathbf f}$ tiles $\Af$.
\item $\mathbf f$ tiles $\mathcal M(\Lambda,\Lt)$ for every immanant-nonnegative pair, or for every pair from an annulus.
\item $\ddot{\mathbf f}$ tiles $\mathcal A(Z)$ for every $Z\in\Gr_{>0}(k+2,n)$.
\end{enumerate}
\end{corollary}
The notions are those of \cite[Definitions~6.27,~7.7 and~8.15]{Gal}, and the equivalence of (i) and (ii) and the steps from (i) to (iii) and from (ii) to (iv) are Galashin's. He writes that it is
not clear how to go back \cite[Remark~8.24]{Gal}.

\section{A matrix for every point}\label{sec:Z}

\begin{lemma}\label{lem:dense}
\begin{enumerate}
\item For every positive ring there is a $C\in\Gr_{>0}(k,n)$ with $\lambda\subset C\subset\lt^\perp$.
\item For every $V\in\Af$ there is a $\Cd\in\Gr_{>0}(k-2,n)$ with $V\subset\Cd^\perp$.
\end{enumerate}
\end{lemma}
\begin{proof}
The tiles of Galashin's tilings are dense \cite[Theorem~7.8]{Gal}. So the positive rings that have a $C\in\Gr_{\ge0}(k,n)$ with $\lambda\subset C\subset\lt^\perp$ are dense in $\Mf$. Since
$\Gr_{\ge0}(k,n)$ is compact, every positive ring has such a $C$. Now let $g$ be an $n\times n$ matrix whose minors of all sizes are positive, so close to the unit matrix that
$(\lambda g^{-1},\lt g^\T)$ is still a positive ring. For example, take $g_{ij}=\varepsilon^{(i-j)^2}$ with a small $\varepsilon>0$. If $C_0$ is a space for this ring, then $C=C_0g$ is one
for $(\lambda,\lt)$. By the Cauchy--Binet formula $C\in\Gr_{>0}(k,n)$. The proof of (ii) is the same, with \cite[Corollary~8.19]{Gal} and $Vg^\T$. Here we need that $\Af$ is open in $\Gr(4,n)$. This is shown at the end of the next proof.
\end{proof}

\begin{lemma}\label{lem:alt}
If $V\in\Af$, then $\alt(V)\in\mathcal A^{\mathrm{flip}}_{n-k-2,n}$.
\end{lemma}
\begin{proof}
Let $V'$ be the matrix with the columns $V'_i=(-1)^iV_i$. If we continue $V$ with the sign $(-1)^{k-1}$ and $V'$ with the sign $(-1)^{n-k-1}$, then $V'_i=(-1)^iV_i$ holds for all integers $i$. So the brackets
$[i\;i{+}1\;j\;j{+}1]$ do not change, and $[1\,2\,3\,j]$ is multiplied by $(-1)^j$. From $j$ to $j+1$ the sign of $[1\,2\,3\,j]$ changes either for $V$ or for $V'$. Together they have $n-4$ changes,
and $V'$ has $n-4-(k-2)$ of them.

This also holds if some of these brackets are zero. The first and the last one are not zero by \eqref{eq:flip}. If $[1\,2\,3\,j]=0$, then $V_j$ is a combination of $V_1$, $V_2$ and $V_3$. The coefficient of $V_3$ is not zero,
because $[1\,2\,j\,j{+}1]>0$. Since $[1\,2\,j{-}1\,j]>0$ as well, $[1\,2\,3\,j{-}1]$ and $[1\,2\,3\,j{+}1]$ have opposite signs. So both sequences have exactly one change between $j-1$ and $j+1$. The same is true for all matrices close to $V$, so $\Af$ is open.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}~(ii)]
By Lemma~\ref{lem:alt} we can use Lemma~\ref{lem:dense}~(ii) for $\alt(V)$, with $n-k$ in place of $k$. We get a $D\in\Gr_{>0}(n-k-2,n)$ with $\alt(V)\subset D^\perp$. Then $V\subset Z:=\alt(D^\perp)$, and $Z\in\Gr_{>0}(k+2,n)$.
\end{proof}

\section{A folded square}\label{sec:square}

Let $(\lambda,\lt)$ be a positive ring. Let $\theta_i$ be the angle from $\lambda_i$ to $\lambda_{i+1}$, and $\pi-\eta_i$ the angle from $\lt_i$ to $\lt_{i+1}$. All $\theta_i$ and $\eta_i$ are in $(0,\pi)$, and
\begin{equation}\label{eq:angles}
 \sum_{i=1}^n\theta_i=(k-1)\pi,\qquad \sum_{i=1}^n\eta_i=(n-k-1)\pi .
\end{equation}
The open outline is a polygon $P$ that does not cross itself \cite[Corollary~6.34]{Gal}. By \eqref{eq:outline} its direction changes by $\theta_i+\eta_i-\pi$ at the corner $\xo_i$, in total by $-2\pi$. So $P$ goes around
clockwise, and the angle inside $P$ at $\xo_i$ is $\theta_i+\eta_i$.

Move the two outlines such that all their corners have at most the distance $r$ from the origin. Let $Q$ be the square with the corners $(\pm R,\pm R)$, where $R\ge6r$, and let $q_1=(-R,-R),q_2,q_3,q_4$ be its corners in
counterclockwise order. Put $A_1=(-R,-.3R)$ and $A_2=(R,-.3R)$, and let $A_3$ be the image of $A_2$ under the rotation about the origin that takes $A_1$ to $A_2$. We want to fold $Q$ such that $q_1,q_2,q_3,q_4$ go to
$A_1,A_2,A_3,A_2$, and $\xo_i$ goes to $\xf_i$.

None of the distances between these $n+4$ points gets larger. For two corners of $P$ this is \eqref{eq:outline}. The sides of $Q$ keep the length $2R$. One diagonal gets the length $0$ and the other one the length
$\abs{A_1A_3}=4R\sin(\omega/2)<2\sqrt2R$, where $\omega=2\arctan.3<\pi/2$ is the angle at $A_2$ in the triangle $A_1A_2A_3$. Finally, a corner of $P$ and a corner of $Q$ have at least the distance $\sqrt2R-r$ before and at
most $\sqrt{1.09}R+r$ after folding, and the second number is smaller because $R\ge6r$.

\medskip\noindent\textbf{Theorem} (Brehm \cite{Bre}, see \cite[Theorem~2.1]{PY}). \emph{Let $x_1,\ldots,x_m$ be points of a convex polygon and $y_1,\ldots,y_m$ points of the plane with $\abs{y_i-y_j}\le\abs{x_i-x_j}$ for all
$i,j$. Then the polygon has a triangulation and a continuous map to the plane that is an isometry on every triangle and takes each $x_i$ to $y_i$.}

\medskip
So there is a continuous map $F:Q\to\C$ that is an isometry on each triangle of a triangulation, with $F(q_j)=A_1,A_2,A_3,A_2$ for $j=1,2,3,4$ and $F(\xo_i)=\xf_i$ for all $i$.

\section{The creases}\label{sec:creases}

The map $F$ makes no distance longer, and it keeps the distance between the two ends of each side of $P$ and of $Q$. So it is an isometry on all these sides. We call the paper \emph{white} where $F$ keeps the
orientation, and \emph{black} where it reverses the orientation. The largest connected regions on which $F$ is a single isometry are the \emph{facets}, and the segments between them the \emph{creases}. If a crease runs straight
through a corner of $P$, we cut it there into two creases. The boundary of $Q$ is called the \emph{rim}.

Look at a point of the paper, and at some range of directions there. Let $w$ and $b$ be the total angles of the white and of the black paper in this range. The two ends of the range make the angle $w+b$ before folding and
$w-b$ after folding, up to multiples of $2\pi$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{At a point inside $Q$ where creases end, $w=b=\pi$.} For $w+b=2\pi$, and $w-b$ is a multiple of $2\pi$, and both colors occur.
\item \emph{No crease crosses a side of $P$ or ends inside a side of $P$ or of $Q$.} On either side of such a point $w+b=\pi$, and $w-b$ is an odd multiple of $\pi$. So the paper there has only one color.
\item \emph{At the corner $\xo_i$ the white angle is $\eta_i$ inside $P$ and $\pi-\eta_i$ outside, and the black angle is $\theta_i$ inside and $\pi-\theta_i$ outside.} Inside, $w+b=\theta_i+\eta_i$, and by \eqref{eq:outline}
$w-b$ is $\eta_i-\theta_i$ up to a multiple of $2\pi$. With $w,b\ge0$ this has only one solution. The angles outside follow from (a).
\item \emph{Every corner of $Q$ has white and black paper, and over the four corners each color has the total angle $\pi$.} Here $w+b=\pi/2$, and $w-b$ is $0,\omega,0,-\omega$ at $q_1,\ldots,q_4$, or $0,-\omega,0,\omega$.
\end{enumerate}
So no facet has an angle larger than $\pi$, and every facet is a convex polygon. (It has the angle $\pi$ only at a corner of $P$ where we cut a crease.) By (d) a facet has at most one side on the rim: two neighboring sides would
make all paper at the corner between them one facet, and two opposite sides would make all of $Q$ one facet. By (b) and (c) every side of $P$ is either a crease, or it runs through the inside of one facet and is a \emph{chord} of it.

\section{Counting facets}\label{sec:count}

Two facets are \emph{neighbors} if they share a crease. Then they have different colors.

\begin{lemma}\label{lem:surplus}
Let $X$ be a nonempty set of facets of one color, $N$ the set of their neighbors, and $\rho$ the number of sides of the facets in $X$ on the rim. Then $\abs N+\rho\ge\abs X+2$.
\end{lemma}
Galashin notes this for t-embeddings, that is, for folded paper of this kind \cite[after Theorem~B]{Gal}. There it is the condition $k_{\min}\ge2$. We give a short proof, because we also need the case of equality.
\begin{proof}
Glue the facets of $X$ and $N$ together along the creases between them. We may assume that the resulting surface $U$ is connected, otherwise we add up. The inside of $U$ is a part of the plane, but there the boundary may touch itself. So we count corners and boundary circles on $U$ itself. Let $c$ be the number of its boundary circles,
let $E$ be the number of the creases that we glued, and $I$ the number of the points inside $U$ where creases end. Let $\alpha$ be the sum of the angles of $X$ at the corners on the boundary of $U$. A convex polygon with $d$ sides has
the angle sum $(d-2)\pi$. So by (a) the angles of $X$ add up to $(E+\rho-2\abs X)\pi=I\pi+\alpha$. Euler's formula is $I-E+\abs X+\abs N=2-c$. Together
\begin{equation}\label{eq:surplus}
 \abs N+\rho-\abs X=2-c+\alpha/\pi .
\end{equation}

Go around one of the boundary circles with $U$ on the left. At each corner let $x$ be the angle of $X$ and $y$ the angle of $N$ in $U$. The path turns to the left by $\pi-x-y$, in total by $2\pi$ on the outer circle and by $-2\pi$ on every inner one.
The folded path turns by $\pi+x-y$ or by $\pi-x+y$, depending on the color of $X$, up to multiples of $2\pi$. It is closed as well, so the total is a multiple of $2\pi$. Hence the sum of the $x$ on each circle is a multiple of $\pi$.

An inner circle does not meet the rim, because otherwise the region behind it would contain the outside of $Q$. So $y\le\pi$ by (a), and the sum of the $x$ is $2\pi+\sum(\pi-y)\ge2\pi$. On the outer circle the $x$ are not all zero. Otherwise this circle would
run around a single facet of $N$, and this facet would have no neighbor in $X$. So $\alpha\ge\pi+2(c-1)\pi$, and \eqref{eq:surplus} is at least $c+1\ge2$.
\end{proof}

If $X$ consists of all facets of one color, then $U=Q$, $c=1$, and $\alpha=\pi$ by (d). So in this case \eqref{eq:surplus} is equal to $2$:
\begin{equation}\label{eq:all}
 \#\{\text{white}\}+\#\{\text{black, with a side on the rim}\}-\#\{\text{black}\}=2,
\end{equation}
and the same holds with the colors exchanged.

\begin{lemma}\label{lem:pairs}
Let $B_1$ and $B_2$ be two black facets. Then the other black facets and the white facets without a side on the rim can be put into pairs of neighbors such that none is left over. The same holds with the colors exchanged.
\end{lemma}
Compare \cite[Lemma~4.2]{Gal}.
\begin{proof}
Leave out $B_1$ and $B_2$. A \emph{seat} of a facet is a neighbor that is still there, or its own side on the rim. By Lemma~\ref{lem:surplus} every set of facets of one color has at least as many seats as members. By the theorems of Hall and of Mendelsohn
and Dulmage we can choose a seat for every facet such that no seat is chosen twice, and such that $f$ is the seat of $f'$ whenever $f'$ is the seat of $f$ \cite{MD}. Let $s$ white and $t$ black facets have their side on the rim as their seat, and let
$W$ be the number of white facets with a side on the rim. The other facets come in pairs, so $\#\{\text{white}\}-s=\#\{\text{black}\}-2-t$. By \eqref{eq:all} with the colors exchanged, $\#\{\text{black}\}-2=\#\{\text{white}\}-W$. So $s=W+t$. But
$s\le W$, hence $s=W$ and $t=0$.
\end{proof}

\section{Cutting along the ring}\label{sec:cut}

Now we cut the paper along $P$. Every facet falls into convex \emph{pieces}, which are joined by chords like the vertices of a tree. Two pieces are neighbors if they share a crease and lie on the same side of $P$. We call the sides of $P$ the \emph{sides on
the ring}.

\begin{lemma}\label{lem:cut}
\begin{enumerate}
\item Take the pieces outside the ring, except for the white pieces with a side on the rim. They can be matched, each one with a neighbor or with one of its own sides on the ring, such that nothing is used twice and no piece is left over. The
same holds with the colors exchanged.
\item All pieces inside the ring can be matched in this way.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) At least two black facets reach into the ring. For by (c) there is black paper inside at every corner of $P$. If it all belonged to one facet, this facet would contain the whole ring because it is convex. But by (c) there is white paper as well. Let $B_1$ and
$B_2$ be two such facets, and take the pairs of Lemma~\ref{lem:pairs}.

Choose one piece of every facet as its \emph{root}. For $B_1$ and $B_2$ it is a piece inside the ring. For a white facet with a side on the rim it is the piece at this side. Every other facet has a partner, and the root is the piece at the crease to the partner.
By (b) this crease lies inside the ring, or outside, or it is a side on the ring. Now match every piece outside that is not a root with the chord that leads from it toward the root of its facet.
If the crease between two partners lies outside the ring, both roots are outside, and we match them with each other. If the crease is a side on the ring, one of the two roots is outside, and we match it with this side. All other roots are inside the ring, except for
the white pieces at the rim, which are left out. Each side on the ring belongs to only one piece outside, so nothing is used twice.

(ii) At least two black facets reach a corner of $Q$. For by (d) there is black paper at every corner of $Q$, and if it all belonged to one facet, this facet would be all of $Q$. Let $B_1$ and $B_2$ be two such facets, and let their roots be pieces outside the ring. Choose the
other roots as before, and match the pieces inside in the same way.
\end{proof}

\begin{figure}[ht]
\centering
\includegraphics[width=.9\linewidth]{graph.pdf}
\caption{The paper outside the ring of Figure~\ref{fig:square}, with a vertex for every piece and an edge for every crease. The red edges are the two matchings of Lemma~\ref{lem:cut}~(i). On the right all black pieces are matched, and two white
pieces at the rim are left out. On the left the colors are exchanged.}\label{fig:graph}
\end{figure}

\section{Numbers on the paper}\label{sec:numbers}

On a white piece $F$ has the form $x\mapsto(\bar\varphi/\varphi)x+\text{const}$, and on a black one $x\mapsto(\psi/\bar\psi)\bar x+\text{const}$. We fix complex numbers $\varphi$ and $\psi$ with this property for every piece. Let $v$ be the vector of a crease between a white and a
black piece, and let it run clockwise around the white piece, so counterclockwise around the black one. Because $F$ is the same on both sides, $\bar\varphi v/\varphi=\psi\bar v/\bar\psi$. This means that
\begin{equation}\label{eq:K}
 v=K\varphi\psi\quad\text{with a real number }K\ne0 .
\end{equation}

\lead{Strips}
Put a white strip of width zero along each side of $P$, outside as well as inside, and along each side of $Q$. If the paper next to it is white as well, put a black strip of width zero between them. So each white strip has one neighbor, and this is
black. The two long sides of a strip have opposite vectors, and \eqref{eq:K} holds for them as well. For the white strip $w_i$ along the side $i$ of the ring we take $\varphi=\lambda_i$. This is possible because $F$ takes $\lambda_i\overline{\lt_i}$ to
$\overline{\lambda_i\lt_i}$. From now on the strips count as pieces, and their long sides as creases.

\lead{The graphs}
Let $\Gamma$ be the graph that has a vertex for each piece outside the ring and an edge for each crease between two of them. In addition it has $n+4$ black vertices, the \emph{ends}, one for each side of $P$ and of $Q$. An end is joined to the white strip at
its side, by an edge with $K=1$. This is a planar graph in the annulus between $P$ and the rim, with $n$ ends on the inner circle and four on the outer one. The paper inside the ring gives a graph $\Gamma_0$ in the same way, with $n$ ends. The \emph{weight} of
an edge is $\abs K$.

\lead{The spaces}
A \emph{white function} gives a real number $f(p)$ to every white piece $p$ such that $\sum_pK_{pp'}f(p)=0$ for every black piece $p'$. A \emph{black function} gives a real number $f'(p')$ to every black piece and to every end $p'$ such that
$\sum_{p'}K_{pp'}f'(p')=0$ for every white piece $p$. For example, the vectors of the sides of a black piece add up to zero, so by \eqref{eq:K} the real and the imaginary part of $\varphi$ are white functions. In the same way $\psi$ gives two black functions. Since $K=1$
at the ends, their values at the ends $1,\ldots,n$ are $\mp\overline{\lt_i}$, with one sign outside and the other one inside the ring.

Let $\Lambda$ be the space of all $(f(w_1),\ldots,f(w_n))$ for white functions $f$ on $\Gamma$, and $\Lt$ the space of all $(f'(1),\ldots,f'(n))$ for black functions $f'$ on $\Gamma$, where $1,\ldots,n$ are the ends on the inner circle. So
$\lambda\subset\Lambda$ and $\lt\subset\Lt$. Let $C$ be the space of all $(f(w_1),\ldots,f(w_n))$ for white functions $f$ on $\Gamma_0$. So $\lambda\subset C$. If $f$ is a white and $f'$ a black function on $\Gamma_0$, then
$\sum_if(w_i)f'(i)=\sum_{p,p'}K_{pp'}f(p)f'(p')=0$, where the second sum runs over all edges. Hence $C\subset\lt^\perp$.

\begin{proposition}\label{prop:numbers}
\begin{enumerate}
\item $C\in\Gr_{\ge0}(k,n)$.
\item $\alt(\Lambda)\in\Gr_{\ge0}(n-k+2,n)$ and $\alt(\Lt^\perp)\in\Gr_{\ge0}(n-k-2,n)$. The minors of $\alt(\Lambda)$ are given by the almost perfect matchings of $\Gamma$ that use none of the four outer ends, and those of $\alt(\Lt^\perp)$ by the ones that use all four.
\end{enumerate}
\end{proposition}
An \emph{almost perfect matching} is a set of edges that meets every piece exactly once and every end at most once. Its weight is the product of the weights of its edges. The minor with the columns $I$ is the sum of the weights of all matchings that use exactly the ends in $I$, among the ends $1,\ldots,n$. We use the following fact.

\medskip\noindent\textbf{Fact} (see \cite[Section~2.3]{Gal}, which refers to \cite{AGPR}). \emph{Let $G$ be a connected planar graph in a disk with black and white vertices, and with $n$ black ends on the circle, numbered in order. The end $i$ is joined to one white vertex $w_i$ only. Let $\kappa$ be the number of the white vertices minus the number
of the black ones without the ends. Let the edges have real numbers $K\ne0$ such that Kasteleyn's rule holds: the product of the signs of $K$ around a face with $d$ white corners is $(-1)^{d+1}$ for an inner face, and for the face between the ends $i$ and $i+1$ it is $(-1)^d$ if $i<n$ and
$(-1)^{d+\kappa+n+1}$ if $i=n$. If $G$ has an almost perfect matching, then the matchings with the weights $\abs K$ give a point $M\in\Gr_{\ge0}(\kappa,n)$. The values of the black functions at the ends form the space $\alt(M^\perp)$. The numbers $K_if(w_i)$, where $f$ is a white function and
$K_i$ is the number of the edge at the end $i$, form the space $\alt(M)$.}

\begin{proof}[Proof of Proposition~\ref{prop:numbers}]
We apply the fact to three graphs. The first one is $\Gamma_0$, but with $K_i=(-1)^i$ at the ends. For this graph $\alt(M)=\alt(C)$. The second one is $\Gamma$ without the outer ends. Here $\alt(M)=\Lambda$. The third one is $\Gamma$ with the outer ends as inner vertices. Here $\alt(M^\perp)=\Lt$. For the last two graphs we
work on the sphere, where the outside of $P$ is a disk.

\emph{The graphs are connected.} The region inside $P$ and the one between $P$ and the rim are connected, and they stay connected without the finitely many points where creases end.

\emph{They have almost perfect matchings.} Inside we use Lemma~\ref{lem:cut}~(ii). Consider the side $i$ of the ring. If the piece next to it is matched with this side, we take the edge from this piece to its strip at the side $i$. The strips that are still free there are matched with each other or
with the end. For the outside we use Lemma~\ref{lem:cut}~(i) in the same way. If the outer ends are not used, each white strip at the rim needs its black neighbor. So the black pieces at the rim are left out in the lemma, and this is the version with the colors exchanged. If all outer ends are used, the black
strips at the rim need their white neighbors, and this is the first version.

\emph{The number $\kappa$.} Let $W$ and $B$ be the numbers of the white and black pieces outside the ring, without the strips. Let $E$ be the number of creases between them, $I$ the number of points outside $P$ and inside $Q$ where creases end, and $s$ the number of sides of $P$ and $Q$ that belong to a black piece outside the ring. The angles
of the black pieces add up to $(E+s-2B)\pi$. By (a), (c), (d) and \eqref{eq:angles} this is $(I+n-k+2)\pi$. Euler's formula for the annulus is $I-E+W+B=0$. There are $n+4$ white and $n+4-s$ black strips. So for the second graph
\[
 \kappa=W-B+s=(I-E+W+B)+n-k+2=n-k+2 .
\]
For the third graph it is $n-k-2$. Inside the ring, the same count with the angle sum $(I+k-1)\pi$ and with $1$ in place of $0$ in Euler's formula gives $\kappa=k$.

\emph{Kasteleyn's rule.} Go around a point of the paper counterclockwise. A black piece with the angle $\beta$ at this point has a first and a second crease there. If they belong to the numbers $K',\varphi'$ and $K'',\varphi''$, then $-K''\varphi''/(K'\varphi')$ is a positive multiple of $e^{i\beta}$, because one crease vector
points away from the point and the other one toward it. The white piece that comes next has the same $\varphi$ at both of its creases. So if the way starts at a white piece with $\varphi_0$, passes $m$ black pieces with the total angle $\beta$, and ends at a white piece with $\varphi_1$, then
\begin{equation}\label{eq:sign}
 \prod K''/K'\quad\text{is a positive multiple of}\quad(-1)^me^{i\beta}\varphi_0/\varphi_1 .
\end{equation}
\begin{itemize}
\item \emph{An inner point where creases end.} Here $\beta=\pi$ and $\varphi_0=\varphi_1$, and the face has $m$ white corners. The sign is $(-1)^{m+1}$, as it should be.
\item \emph{The corner $i$, outside the ring.} The way goes from $w_{i+1}$ to $w_i$, with $\beta=\pi-\theta_i$ and $d=m+1$. For $i<n$ the number $\lambda_{i+1}/\lambda_i$ is a positive multiple of $e^{i\theta_i}$, and the sign is $(-1)^{m+1}=(-1)^d$. For $i=n$ we have $\lambda_1=(-1)^{k-1}\lambda_{n+1}$, and the sign is
$(-1)^{m+k}$. This is $(-1)^{d+\kappa+n+1}$, because $\kappa+n$ and $k$ have the same parity.
\item \emph{The corner $i$, inside the ring.} Now the way goes from $w_i$ to $w_{i+1}$, with $\beta=\theta_i$ and $d=m+1$. The sign is $(-1)^m$ for $i<n$ and $(-1)^{m+k-1}$ for $i=n$. The two edges at the ends contribute $(-1)^i(-1)^{i+1}$ for $i<n$ and $(-1)^{n+1}$ for $i=n$. Together this is $(-1)^d$ and
$(-1)^{d+k+n+1}$, as it should be.
\item \emph{The rim.} It gives one more inner face of the second and of the third graph. We multiply \eqref{eq:sign} over the four corners of $Q$. The numbers $\varphi$ of the four white strips cancel, the edges at these strips are used twice, and by (d) the black angles add up to $\pi$. So if $m$ black pieces are passed in
total, the sign is $(-1)^{m+1}$. The number of white corners of this face is $m$ in the second graph and $m+4$ in the third one.\qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}~(i)]
By \cite[eq.~(4.11)]{Gal} $\Lambda^\perp\subset\Lt$. So $(\Lambda,\Lt)$ has all the properties that we want, except that some minors of $\Lambda^\perp$ and $\Lt$ can be zero. To avoid this, take a matrix $g$ as in the proof of Lemma~\ref{lem:dense}, with all minors positive and so close to the unit matrix that
$(\lambda g,\lt g^{-\T})$ is a positive ring. Let $(\Lambda_0,\Lt_0)$ be the pair that we have just constructed, for this ring. Put $\Lambda=\Lambda_0g^{-1}$ and $\Lt=\Lt_0g^\T$. Then $\lambda\subset\Lambda$ and $\lt\subset\Lt$, and by Cauchy--Binet all minors of $\Lambda^\perp=\Lambda_0^\perp g^\T$ and of $\Lt$ are positive.

It remains to find a graph. Let $h$ be the matrix with the entries $(-1)^{i+j}(g^{-1})_{ij}$. All its minors are positive as well, and
\[
 \alt(\Lambda)=\alt(\Lambda_0)h,\qquad \alt(\Lt^\perp)=\alt(\Lt_0^\perp)h .
\]
Such a matrix is a product of a diagonal matrix with positive entries and of matrices that differ from the unit matrix by one positive entry next to the diagonal \cite[Theorem~1.1]{Lam}. For the spaces of a graph, the multiplication by a diagonal matrix changes the weights at the ends, and the multiplication by one of the other matrices adds
a new edge, a bridge, between two neighboring ends on the inner circle \cite[Lemma~7.6]{Lam}. Both spaces change in the same way. So the pair $(\Lambda,\Lt)$ comes from an annulus.
\end{proof}

\section{What follows}\label{sec:follows}

\begin{proof}[Proof of Corollary~\ref{cor:union}]
Let $V\in\Af$. Take $Z$ from Theorem~\ref{thm:main} and $\Cd$ from Lemma~\ref{lem:dense}. Then $V\subset\Cd^\perp\cap Z$, and both have dimension $4$. Conversely, $\Cd^\perp\cap Z$ is in $\Af$ for all $\Cd\in\Gr_{>0}(k-2,n)$ and $Z\in\Gr_{>0}(k+2,n)$ \cite{AHTT}, \cite[eq.~(8.35)]{Gal}.
In the same way, a positive ring satisfies $\lambda\subset C\cap\Lambda$ and $\lt\subset C^\perp\cap\Lt$ with the pair of Theorem~\ref{thm:main} and the $C$ of Lemma~\ref{lem:dense}, and all these spaces have dimension $2$. The converse is \cite[Corollary~6.35]{Gal}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:tilings}]
(i) and (ii) are equivalent by \cite[Corollary~8.18]{Gal}. The steps from (i) to (iii) and from (ii) to (iv) are the proof of \cite[Theorem~8.22]{Gal}, which works for all such sets of cells.

\emph{From (iv) to (ii).} Let $V\in\Af$ be orthogonal to $\Cd_1$ and $\Cd_2$, two points in cells of $\ddot{\mathbf f}$. Take a $Z\in\Gr_{>0}(k+2,n)$ with $V\subset Z$. Then $V=\Cd_1^\perp\cap Z=\Cd_2^\perp\cap Z$, because all three spaces have dimension $4$. By (iv) $\Cd_1=\Cd_2$. So the tiles in $\Af$ are
disjoint, and a point of a tile has only one $\Cd$. The pairs $(\Cd,V)$ with $\Cd$ in one given cell, $V\in\Af$ and $V\subset\Cd^\perp$ form a manifold of dimension $4(k-2)+4(n-k-2)=\dim\Gr(4,n)$. By invariance of domain the map $(\Cd,V)\mapsto V$ is a homeomorphism from it to an open set. It remains to show that the tiles are
dense. Let $V\in\Af$, and choose $Z$ again. By Lemma~\ref{lem:dense} $V\in\mathcal A(Z)$, and by (iv) there are points of the tiles of $\mathcal A(Z)$ arbitrarily close to $V$. They are in $\Af$, because $\Af$ is open in $\Gr(4,n)$.

\emph{From (iii) to (i).} This is the same argument with part (i) of Theorem~\ref{thm:main} and of Lemma~\ref{lem:dense}. The pairs from an annulus are enough. The dimension of the manifold is now $(2n-4)+2(k-2)+2(n-k-2)=4n-12$, and this is the dimension of the manifold of all pairs of orthogonal planes.
\end{proof}

\lead{Without tilings}
Only Lemma~\ref{lem:dense} uses the tilings of the ambient amplituhedra, and the folded square gives a second proof of it. By Proposition~\ref{prop:numbers} the paper inside the ring is a $C\in\Gr_{\ge0}(k,n)$ with $\lambda\subset C\subset\lt^\perp$, and the matrix $g$ makes it positive as before. This is part (i). For part (ii) let $V\in\Af$. There is a
positive ring with $V=\{v:vQ_\lambda\in\lt\}$, where $Q_\lambda$ is a symmetric matrix with the kernel $\lambda$ \cite[Theorem~8.3]{Gal}. Let $C$ be as in part (i). Then $\Cd=CQ_\lambda$ is in $\Gr_{>0}(k-2,n)$ by \cite[Corollary~3.14]{Gal}, which takes the cell of all positive points to the cell of all positive points, and $(cQ_\lambda)\cdot v=c\cdot(vQ_\lambda)=0$ for $c\in C$ and $v\in V$.

Even-Zohar, Lakrec and Tessler, and these authors with Parisi, Sherman-Bennett and Williams, showed (iv) for the cells of the BCFW recursion \cite{ELT,ELPTSW}. With the step from (iv) to (i) this gives a second proof of the tilings of $\Mf$ in \cite[Theorem~7.8]{Gal}. In \cite[Remark~8.26]{Gal} it is left open whether this is possible.

\section{Limits and checks}\label{sec:checks}

\lead{All external data}
In Corollary~\ref{cor:tilings} the cells have to tile the amplituhedra of all $Z$, or of all pairs. We do not know whether it is enough that they tile the amplituhedron of a single $Z$.

\lead{One pair for both parts}
Galashin indicates that for a pair from an annulus the methods of \cite{GalII} show that the space of all $v$ with $vQ_\lambda\in\lt\oplus\Lambda^\perp$ is in $\Gr_{>0}(k+2,n)$ \cite[Remark~8.27]{Gal}. This space contains the point $V$ of $\Af$ that belongs to the ring. So the
pair of part (i) also gives a matrix $Z$ for part (ii). In all our examples it did.

\lead{Checks}
The program that comes with this paper folds the square around 122 random positive rings with $n\le8$, each time in two ways. It works with rational numbers and does not round. It checks (a) to (d), Lemmas~\ref{lem:alt},~\ref{lem:surplus} and~\ref{lem:cut}, the number
$\kappa$, Kasteleyn's rule at every point, and the signs of all minors and of all polynomials of \cite[Definition~6.6]{Gal}. For comparison, these polynomials took both signs for 166 of 200 random pairs with positive $\Lambda^\perp$ and $\Lt$ ($n=6$, $k=3$). The figures are
drawn from one of the foldings.

\section*{A note on process}
{\small\noindent
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text, software and other artifacts of this program were primarily generated by AI coding harnesses (OpenAI Codex and Anthropic Claude Code) operating adversarially: results were reviewed in multi-model audits, each system checking work produced by the other. The author designed and directed the research program.

The program that comes with the paper checks finitely many cases and is not a part of the proof. The proof was checked by reading.

The decision to circulate this paper, and the judgment that the process behind it makes the results worth a referee's time, are the author's. The results are offered as proof candidates pending external review. No priority claim is made.\par}

\vfill
\noindent\begin{minipage}{\linewidth}
\footnotesize\color{dim}\textcopyright\ 2026 Adam Guetz. Text and figures are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The accompanying original code is licensed under
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache 2.0}.\end{minipage}
\end{document}